\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.07in,top=1.02in,bottom=1.05in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype,booktabs,xcolor,fancyhdr,tikz,hyperref}
\definecolor{navy}{HTML}{133450}
\definecolor{pine}{HTML}{006A63}
\definecolor{clay}{HTML}{963B20}
\definecolor{graytext}{HTML}{465768}
\hypersetup{pdfauthor={Kunal Tyagi},colorlinks=true,linkcolor=navy,citecolor=pine,urlcolor=pine,
pdftitle={Choosing a causal network after the stream},
pdfsubject={Retrospective prefixes, continuations and positional variation}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\ind}{\mathbf 1}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\smallhead}[1]{\par\smallskip\noindent{\color{pine}\textbf{#1}}\enspace}
\newcommand{\nm}[1]{\lVert #1\rVert}

\newcommand{\eps}{\varepsilon}

\newcommand{\T}{\mathsf T}

\newcommand{\row}{\mathrm{row}}
\newcommand{\en}{\mathrm{ent}}

\newcommand{\ang}[1]{\langle #1\rangle}
\begin{document}
\thispagestyle{empty}
\newcommand{\rd}{\mathrm d}
\newcommand{\calA}{\mathcal A}
\newcommand{\calP}{\mathcal P}
\newcommand{\qq}{s'}
\newcommand{\norma}[1]{\nm{#1}_{\rho}}
\newcommand{\normb}[1]{\nm{#1}_{\rho,2}}
\newcommand{\one}{\mathbf 1}
\newcommand{\del}{\delta}
\newcommand{\sech}{\operatorname{sech}}
\newcommand{\Lip}{\operatorname{Lip}}
\begin{center}
{\color{navy}\LARGE\bfseries Choosing a causal network after the stream\par}
\vspace{.48em}
{\large Retrospective prefixes, continuations and positional variation\par}
\vspace{.55em}
{\normalsize Kunal Tyagi\par}
{\small\href{mailto:hello.jay.tyagi@gmail.com}{\textnormal{hello.jay.tyagi@gmail.com}}\par}
\vspace{.22em}
{\small 1 January 2027}
\end{center}

\begin{abstract}
Read an ordered sequence once. Only afterwards choose a causally masked residual attention network, its depth and width, a historical prefix and a continuation. We give one deterministic message preserving mean outputs, outputs on the continuation and first parameter differentials uniformly over these choices. At high dimension with positional increments bounded by $1/i$, the sharp number of bits for access to every prefix is $\Theta(K\log d\log(2n))$, where $n$ is the stream length, $K=\eps^{-1/(1/r+1/s-1)}$, the tokens lie in the unit $\ell_r$ ball and input rows are bounded in $\ell_s$, with $1/r+1/s>1$. For terminal access a single pass uses $O(K\log(2dn/\eps))$ bits. We bound the total residual time and operator norms. A positional offset may be chosen after the pass with increments of order $1/i$ at index $i$. With positive residual time, allowing increments of order $i^{-\beta}$ for $0\le\beta<1$ raises the cost to order $n^{1-\beta}$ at fixed small accuracy and dimension. We also give sharp joint rates in length and accuracy for fixed dimension, including Euclidean inputs and projections. Even the differential at a model with zero offsets can require that many bits. The upper bounds use slowly varying analytic functions of a hypothetical token and a direct decoder for signed prefix statistics. At fixed dimension and public horizon, a joint reconstruction gives positive weights at the same sealed message size. We exhibit an exact pole for a coarse signed decoder and test the positive construction against direct quantization.
\end{abstract}

\section{Replaying a decision}

A data owner has discarded the original training sequence. The next experiment changes the features, the attention matrices and the number of updates. The analyst may also wish to stop at an earlier time, append a different prompt and measure how the resulting objective changes under a parameter perturbation. Can one small message support all these experiments?

Even one step distinguishes two orders of the same multiset. In width one start from $z_{0,i}=x_i$ and update to $z_{1,i}=x_i+\tanh(i^{-1}\sum_{a\le i}x_a)$. The sequences $(1,-1)$ and $(-1,1)$ have identical unordered moments of every degree. Their final means are $\tanh(1)/2$ and $-\tanh(1)/2$. No summary of the unordered empirical law can guarantee error below $\tanh(1)/2$ on both.

The second step introduces a further dependence on order. At the first step the token at position $i$ reads the empirical measure of the first $i$ tokens. At the next step the same read uses $i$ representations that were each formed from a different prefix. Knowing the unordered distribution of the entire data set loses this structure. Storing a separate high-accuracy distribution at every time can also be wasteful.

Our approach is to control a sequence of functions. At each time, impose a hypothetical input at the query side while keeping the actual source trajectory fixed. As time advances by one step this function changes little, even when the new observation is entirely different from the old one. A bound on this change in a particular analytic norm makes cumulative approximations sufficient for the interacting dynamics and their parameter derivatives.

\smallhead{Where the boundary lies.}
In the compressible range of exponents, at fixed small accuracy and fixed dimension, all historical cuts without positional signals take order $\log n$ bits. A position coordinate with first differences at most $1/i$ preserves this rate. Replacing $1/i$ by $1/\sqrt i$ allows order $\sqrt n$ independent choices even at width one. The rates refer to uniform guarantees when the experiment is chosen after reading the message. A single model trained in advance can have a much cheaper state.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.90cm,y=.72cm,font=\footnotesize]
\draw[->] (0,0)--(6,0) node[below] {$i$};
\draw[->] (0,0)--(0,2.7);
\draw[navy,thick] plot coordinates{(.4,.45)(1,2.4)(1.6,.25)(2.2,2)(2.8,.55)(3.4,2.5)(4,1.8)(4.6,.3)(5.2,2.2)(5.8,.6)};
\draw[pine,very thick,domain=.35:5.8] plot (\x,{.85+.35*ln(1+\x)});
\node[navy] at (2.8,3) {Observed states can jump};
\node[pine] at (2.8,-.5) {At a fixed query the field drifts slowly};
\begin{scope}[xshift=6.4cm]
\draw[->] (0,0)--(6,0) node[below] {$\beta$};
\draw[->] (0,0)--(0,2.7);
\draw[thick,navy] (0,2.3)--(4.8,0);
\fill[pine] (4.8,0) circle (2pt);
\node[below] at (4.8,0) {$1$};
\node at (2.7,3) {Power of $n$ at fixed error};
\node[navy] at (3.8,1.75) {$1-\beta$};
\node[pine,align=center] at (1.45,.55) {Logarithmic\\at $\beta=1$};
\end{scope}
\end{tikzpicture}
\caption{The first panel is schematic. The second assumes fixed dimension, selectable additive positions and $T\ge1$. At $\beta=1$ the sealed terminal cost is bounded independently of length.}
\end{figure}
\section{What the message must answer}

\smallhead{Sequence and architecture.}
Let $X$ be the unit ball of $\ell_r^d$, $1\le r,s\le\infty$, write $s'$ for the dual exponent of $s$, and put
\[
 \alpha=1/r-1/s'=1/r+1/s-1 .
\]
The observations $x_1,\ldots,x_n\in X$ arrive in order, with no regularity condition on this sequence. A read selects a cut $1\le k\le n$ and appends any finite sequence of tokens in $X$, of length $v\ge0$. Denote the resulting sequence, of length $m=k+v$, by $x_1,\ldots,x_m$ for this read alone. In the terminal experiment only $k=n$ is allowed. The archive experiment allows every $k$.

At any finite width and depth $L$, define a field on $X$ at each position. Start with $z_{0,i}(x)=Ax+b+p_i$. Suppressing the layer index $j$ on all right-hand terms, set
\begin{align}
 S_{ia}(x,y)&=z_i(x)^\T P z_a(y),\qquad
 (Z_i,V_i)(x)=\frac1i\sum_{a=1}^i e^{S_{ia}(x,x_a)}(1,Dz_a(x_a)),\label{eq:head}\\
 H_i(x)&=V_i(x)/Z_i(x),\nonumber\\
 z_{j+1,i}(x)&=z_{j,i}(x)+h_j\tanh\!\left(Bz_i(x)+CH_i(x)+b_j\right).\label{eq:step}
\end{align}
The hyperbolic tangent acts coordinatewise. The actual state is $z_{j,i}(x_i)$. The self term $a=i$ always uses the observed source token, including when the field is evaluated at another $x$. In particular the true state at each position has exactly the usual inclusive causal mask. Only the residual \emph{depth} steps have a fixed total time. Attention sees all earlier observations, with no fixed window.

\smallhead{Parameter bounds.}
Write $\nm{A}_{\row,s}=\max_i\nm{A_{i,:}}_s$ and $\nm P_{\en}=\sum_{i,j}|P_{ij}|$. Fix $B_*\ge1$, $T\ge0$ and $0\le\beta\le1$. At initialization, at readout and in every layer impose
\begin{align}
 &\nm A_{\row,s},\ \nm b_\infty,\ \nm a_1,\ \nm p_{\beta}\le B_*,
 \qquad h_j\ge0,\quad\sum_j h_j\le T,\label{eq:bud}\\
 &\nm B_{\row,1},\ \nm C_{\row,1},\ \nm D_{\row,1},\
 \nm P_{\en},\ \nm{b_j}_\infty\le B_*,\nonumber\\
 &\nm p_\beta=\max\left\{\max_i\nm{p_i}_\infty,\ \max_{i<m}i^\beta\nm{p_{i+1}-p_i}_\infty\right\}.\nonumber
\end{align}
An empty maximum is zero. The $a$ in $\nm a_1$ is the readout vector. Matrix parameters are shared across positions, and may change between layers. The positional path $p$ is selected at read time and may be identically zero. We charge no storage for the analyst's model. This convention is consequential when positions are learned independently.

\smallhead{Measurements.}
The message must approximate
\[
 J_m=\frac1m\sum_{i=1}^m a^\T z_{L,i}(x_i)
 \quad\text{and}\quad a^\T z_{L,i}(x_i)\quad (k<i\le m).
\]
For each of these it must also approximate the directional differential in every parameter direction of norm at most one. Take the maximum of the corresponding block norms in \eqref{eq:bud}, including the norm on the positional path. Step sizes are held fixed. These are ordinary ambient derivatives, also at a boundary. A tied parameter has the same perturbation in every occurrence. The error requirement for each scalar is absolute error at most $\eps$, simultaneously over all measurements, networks and reads. The decoder may depend on the cut, but its output for a differential will be the derivative of its own approximate value at fixed cut and inputs.

The string contains the stream length. The working storage bound counts persistent bits between arrivals, including the current index. Local arithmetic, processing the current token and decoding use separate workspace. We also discuss the size of a sealed message, after all updates cease, if the length is public. Exact arithmetic conventions are given in Section~\ref{sec:cost}.

\section{Results and distinctions}

\begin{theorem}[Terminal and retrospective reads]\label{th:main}
Fix $r,s,B_*,T,\beta$ with $\alpha>0$. Let $0<\eps\le1/2$, $K=\eps^{-1/\alpha}$ and $b_\eps=K\log(2d/\eps)$. There are deterministic one-pass schemes with the following persistent bit bounds, without advance knowledge of $n$.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Position constraint & Terminal & Archive\\
\midrule
$\beta=1$ & $O(b_\eps+K\log(2n))$ & $O(b_\eps\log(2n))$\\
$0\le\beta<1$ & $O_\beta(b_\eps n^{1-\beta})$ & $O_\beta(b_\eps n^{1-\beta})$\\
\bottomrule
\end{tabular}
\end{center}
All constants can also depend on $r,s,B_*,T$. With public $n$ a sealed terminal message at $\beta=1$ needs only $O(b_\eps)$ bits. The decoder works directly on the retained statistics. At $\beta=1$ its operation count in the arithmetic model below is polynomial in $1/\eps,\log(2dn)$, network size and continuation length.
\end{theorem}

\begin{theorem}[Obstructions]\label{th:lower}
For sufficiently small $\eps$ and $d\ge K^2$, with $\alpha>0$, the terminal and archive costs are at least $\Omega(K\log d)$ and $\Omega(K\log d\log(2n))$, respectively, even with public length and no positions. These lower bounds require only the mean read without layers. If $T\ge1$, asking just for the response on the first appended token can enforce the same bounds. If $\alpha\le0$, the corresponding bounds at fixed small accuracy are $\Omega(d)$ and $\Omega(d\log(2n))$.

For any fixed $\beta<1$, $T\ge1$ and sufficiently small fixed $\eps$, terminal access can require $\Omega_\beta(n^{1-\beta})$ bits at $d=1$. This holds for values alone with a selectable position path, and for the differential alone at a \emph{single fixed} width-one model with $p=0$. All lower bounds allow simultaneous randomized success with probability at least $2/3$ per input.
\end{theorem}

Consequently the archive cost for $\beta=1$ matches the lower bound in high dimension, with no polynomial-growth restriction on the sequence length. The terminal bound matches there for a sealed message, or during streaming if $n$ is polynomial in $d$. For $\beta<1$ and $T\ge1$ the result is sharp in $n$ at fixed dimension and sufficiently small accuracy. Section~\ref{sec:fixed} resolves the joint dependence on accuracy and length at fixed dimension and positive residual time.

\smallhead{Which history is recoverable?}
Archive access includes choosing a cut and appending arbitrary new tokens. It does not include reading an omitted historical token's own output. For that stronger task take $x_i\in\{-1,1\}$, the identity input, no layers and scalar readout one. At error below one, all $n$ bits would be recoverable. Nor does the theorem assert stability if an approximate output is sampled to generate a different future stream. The comparisons fix the same continuation on both sides, uniformly over its selection.

\smallhead{The Euclidean boundary.}
For $r=s=2$ the first projection alone can test every Euclidean direction. The high-dimensional obstruction therefore persists even before attention. A known $k$-dimensional subspace with an orthonormal basis allows encoding the $k$ coordinates instead. Composing the initial projection and its direction with that basis cannot increase the Euclidean row norms. The fixed-dimensional results then apply for fixed $k$. This argument assumes a public basis and does not charge an unknown subspace as free data.

\subsection{Prior work}
\begin{center}\small
\begin{tabular}{@{}p{.33\linewidth}p{.57\linewidth}@{}}
\toprule
Setting & What is available for later decisions\\\midrule
Unordered networks \cite{unordered,fixedlaw} & Architecture and derivatives on one empirical law, without causal cuts.\\
Attention coresets \cite{liberty} & Queries on supplied keys and values.\\
Path summaries \cite{lyons,signature} & Ordered integrals for subsequent computation.\\
Persistent sketches \cite{wei} & Retrospective access for their prescribed statistics.\\
This archive & A cut, continuation, causal network and directional tests, with a sharp high-dimensional rate at $\beta=1$.\\
\bottomrule
\end{tabular}
\end{center}

\smallhead{What is already available.}
The companion work \cite{unordered} stores an unordered empirical law before selection of a bounded residual attention network. It develops the analytic test class, anchor decomposition, division of symmetric multiplicities and a signed-counter proof. We reproduce the parts needed here, including the use of a finite list of derivatives for direct evaluation. Earlier results on approximate sufficient statistics \cite{pass}, model-independent coresets \cite{tukan}, tensor summaries \cite{chhaya} and attention coresets \cite{liberty} place compression prior to a later computation in a broad established context. A claim about merely computing a gradient on a smaller statistic would miss the issue here.

\smallhead{Order and persistence.}
Path signatures and sequential kernels \cite{lyons,kiraly,signature} can encode ordered interactions through iterated integrals and ordered moments. The factorial convergence of some such expansions does not by itself apply to iterated \emph{normalized} prefix attention. In streaming, persistent sketches \cite{wei} and interval frequency summaries \cite{ben} already retain historical information about frequencies. The counter reduction used here is related to mergeable frequent-item summaries \cite{merge}. Our one-pass construction is chronological. We make no arbitrary-tree merge claim. Even in the elementary case of frequencies, an absolute tolerance measured against the full stream differs from a tolerance measured against the length of each requested prefix.

\smallhead{Causal computation.}
Studies of masked attention as a memory \cite{composition}, of sensitivity \cite{emadi}, and of causal universality across lengths \cite{resolution} address distinct aspects of this question. A modulus for the \emph{observed tokens} would exclude many streams considered here. He and Yu \cite{he} study, among other problems, accuracy at successive prefixes from states available at those times on a fixed dictionary. Our message must remain usable when even the input projection has not been selected, and a retrospective query uses only the final message. Augmenting every row by its position would leave a discontinuous order comparison in the mask. An unordered approximation for smooth functions of the augmented row does not supply a bound on that comparison.

\smallhead{Proof plan.}
We first convert a smooth test of a single token into a sum of bounded vector pairings. We then store approximations to the primitive of each vector stream. A direct difference of noisy primitives could be far too large for a nonlinear computation. We instead take differences over bins whose lengths match the primitive's accuracy. These differences define bounded signed functionals. Summation by parts controls their cumulative action on a moving test, and a stability argument keeps every normalization positive. Omitting sufficiently early blocks is justified separately for a terminal read.

\section{A fixed representation of the input geometry}\label{sec:repr}

For smooth scalar $f$ on a neighborhood of $X$, use ordered coordinate words $I$ of length $\ell$ and define
\[
 A_\ell(f)=\frac1{\ell!}\left\|\left(\sup_{x\in X}|\partial_I f(x)|\right)_{I\in[d]^\ell}\right\|_s,
 \qquad \norma f=\sum_{\ell\ge0}\rho^\ell A_\ell(f),\qquad 0<\rho\le1 .
\]
Here $A_0(f)=\sup_X|f|$. Suprema are inside the coordinate norm. Write $\calA$ for the functions of finite norm, and $\nm Q_{\calA^*}$ for the norm of a linear functional on this space. A point evaluation has norm one. All claims below apply for any sufficiently small fixed $\rho$, depending only on the architecture budgets. Write $q=1/\alpha$ for the storage exponent.

\begin{lemma}[Single-token factorization, after \cite{unordered}]\label{lem:feature}
For $\alpha>0$ there are vectors $U_\ell(x)$ and linear maps $V_\ell$ on tests with
\[
 f(x)=\sum_{\ell\ge0}\ang{V_\ell(f),U_\ell(x)},\qquad
 \nm{U_\ell(x)}_r\le1,\quad
 \nm{V_\ell(f)}_s\le C4^{-\ell}\norma f.
\]
A coordinate name costs $O((1+\ell)\log(2d))$ bits. Each coefficient of $V_\ell$ is a linear combination of at most a constant number of derivatives of order $\ell$ evaluated at publicly specified sparse points.
\end{lemma}

\begin{proof}
In what follows a dyadic step is an integral power of two. Choose $\eta<1$ dyadic with $(2\eta^r)^\alpha\le\rho/16$. Round $x$ toward zero on this grid, obtaining $a$, and put $y=x-a$. Then $\nm y_r\le1$, $\nm y_\infty\le\eta$ and $\nm y_{s'}\le\eta^{r\alpha}$. Let $S$ consist of the nonzero coordinates of $a$ paired with their amplitudes. Its size is at most $P_0=\lfloor\eta^{-r}\rfloor$. Allow as names all such feasible sets, including subsets. Write $a_E$ for the vector named by $E$.

Taylor expansion at $a$ converges absolutely. The order-$\ell$ majorant and the remainder after order $\ell-1$ are both bounded by $A_\ell(f)\nm y_{s'}^\ell$, by H\"older and the one-variable remainder on the segment. For each ordered word put
\[
 c_{E,I}=\frac1{\ell!}\sum_{F\subseteq E}(-1)^{|E|-|F|}\partial_I f(a_F).
\]
Summing over $E\subseteq S$ gives $\partial_I f(a)/\ell!$. For $|E|=j$ this mixed difference is an integral of a derivative of order $\ell+j$ over the rectangle spanned by the named coordinates, divided by $\ell!$. The rectangle lies in $X$ and has volume at most one. Prepend its coordinate indices in increasing order to $I$. Each resulting word comes from at most $(2/\eta)^j$ amplitude choices for this $j$. Thus
\[
 \nm{(c_{E,I})}_{s}
 \le\sum_{j=0}^{P_0}(2/\eta)^{j/s}
      \frac{(\ell+j)!}{\ell!}A_{\ell+j}(f)
 \le C(2/\rho)^\ell\norma f ,
\]
using $(\ell+j)!/\ell!\le j!2^{\ell+j}$.

Now use only sorted words. Let $m_I$ count their distinct permutations and let $w_I$ be the smallest power of two at least $m_I^{1/s'}$. Pair
\[
 u_{\ell,E,I}=\one\{E\subseteq S\}w_I y_I,\qquad
 b_{\ell,E,I}=(m_I/w_I)c_{E,I},\qquad y_I=\prod_{j=1}^{\ell} y_{i_j}.
\]
This accounts for all permutations. Since $(m_I/w_I)^s\le m_I$, the tested array $b_\ell$ obeys the preceding coefficient bound. For $v_I=|y_I|^r$ the multinomial formula gives $\sum_I m_Iv_I\le1$. With $z=(2\eta^r)^{-1}$,
\[
 \sum_I v_I\le z^{-\ell}\prod_i(1-z|y_i|^r)^{-1}
     \le (2\eta^r)^\ell e^{\eta^{-r}}
\]
since $z|y_i|^r\le1/2$. Interpolate these inequalities at exponent $r/s'$, using only the last one when $s'=\infty$. As $1-r/s'=r\alpha$, $w_I\le2m_I^{1/s'}$ and at most $2^{P_0}$ subsets occur, we obtain
\[
 \nm{u_\ell}_r\le 2^{1+P_0/r}\exp(\alpha\eta^{-r})(2\eta^r)^{\ell\alpha}.
\]
Choose a public power of two $H$ at least the prefactor and a dyadic $\omega\in[(2\eta^r)^\alpha,\rho/8]$. Divide $u_\ell$ by $H\omega^\ell$ and multiply $b_\ell$ by the same factor. These are $U_\ell,V_\ell$. The name contains at most $P_0$ signed grid tags and one sorted word. Constants may be extremely large.
\end{proof}

\smallhead{The cost of the radius.}
Taking the largest admissible dyadic $\eta$ gives $\eta^{-r}$ between $2(16/\rho)^{1/\alpha}$ and $2^{r+1}(16/\rho)^{1/\alpha}$. The displayed sufficient normalization $H$ grows exponentially in this quantity for fixed $r$. The radius in Lemma~\ref{lem:slow} in turn reflects the denominator floor $e^{-B_*(3B_*+T)^2}$ and the growth of tangents, as well as the product of layerwise stability factors. These are sufficient choices. They give neither a necessary dependence on $B_*,T$ nor useful uniform constants as $\alpha$ tends to zero.

\section{A chronology of approximate sums}\label{sec:primitive}

We need to retain partial sums inside blocks, including partial sums in the middle of a block that has long since ended. The following elementary construction separates an endpoint case, $q=1$, in which the cost of a naive hierarchy would accumulate across scales.

\begin{lemma}[Historical sums on one block]\label{lem:history}
Consider at most $M$ arriving vectors with $\ell_r$ norm at most one, with $M$ a power of two. Suppose names for their coordinates take $b$ bits. For a dyadic $0<\Delta<1$ a one-pass message estimates every partial sum with error at most $C\Delta M$ in $\ell_{s'}$. Its sealed size is
\[
 O\!\left(\Delta^{-q}(b+\log(2/\Delta))\right).
\]
During arrival an additional $O(\Delta^{-q}\log(2M))$ bits suffice. The block length and offsets are known separately. After sealing, the accuracy parameter can be increased to any coarser dyadic step by using the message alone, with the same bounds independent of the number of coarsenings.
\end{lemma}

\begin{proof}
We first record a single-interval estimate. Round toward zero to multiples of $h\le1$, with $h$ dyadic, and retain signed sums with $J=\lceil h^{-r}\rceil$ slots. Whenever necessary subtract the $(J+1)$st largest magnitude from every magnitude, clipping at zero and preserving the remaining signs. A rounded arrival has at most $h^{-r}$ nonzero entries and $\ell_1$ norm at most $h^{1-r}$. After $t$ arrivals with retained vector $c$, the coordinate error against the rounded sum is at most
\[
 \frac{th^{1-r}-\nm c_1}{J+1}.
\]
Indeed addition preserves the deficit bound by the triangle inequality, and a reduction of magnitude $z$ increases the numerator by at least $(J+1)z$. Including rounding, each coordinate error in $c/t$ is at most $2h$. In each coordinate the counter stays between the total negative and positive contributions of the original inputs. Hence its error is at most the sum of absolute contributions there and the mean error has $\ell_r$ norm at most one by Minkowski. Interpolation gives error at most $(2h)^{r\alpha}$ in $\ell_{s'}$. The same coordinate bound on the counters gives $\nm{c/t}_r\le1$. At closure round $c/t$ toward zero to grid $h$, at additional error at most $h^{r\alpha}$. Later coarsening this grid is exactly the same as rounding $c/t$ to the coarser grid once.

\smallhead{The case $q>1$.}
Fix $1/q<\theta<1$. At scale $j\ge0$, partition into aligned intervals of length $M2^{-j}$ down to length one. Put $\Delta_j=\Delta 2^{\theta j}$. At levels with $\Delta_j<1$, use the preceding estimate with the largest dyadic $h\le\Delta_j^{1/(r\alpha)}$ for each interval, sealing each as soon as it ends. For larger levels return zero. A prefix is a disjoint union of at most one completed interval at each scale by binary expansion. Its error is therefore bounded by
\[
 C M\sum_{j\ge0}2^{-j}\Delta_j\le C_\theta M\Delta .
\]
An omitted interval has error at most its length. The total slots over all levels are bounded by $C\Delta^{-q}\sum_{j\ge0}2^{(1-\theta q)j}$. Sealed magnitudes use $O(\log(2/\Delta))$ bits. Only the intervals in progress need unnormalized counters, and at most one per level is in progress. Reserve and address slots by level and interval from the known geometry. Coarsening discards newly omitted levels and rounds sealed means to the new grids. The finer original counter errors are still below the coarser tolerance. Slot counts also shrink since each rounded mean has $\ell_r$ norm at most one.

The two geometric constants are $(1-2^{-(1-\theta)})^{-1}$ for error and $(1-2^{1-\theta q})^{-1}$ for slots. Taking $\theta=(1+1/q)/2$ makes both of order $(q-1)^{-1}$ as $q\downarrow1$, even before rescaling the accuracy. This hierarchy is not uniform at the endpoint.

\smallhead{The critical case $q=1$.}
Here $r=s=1$. Split each coordinate into positive and negative channels. The nonnegative vectors still have $\ell_1$ norm at most one. Run the counter algorithm with $h=\Delta$ through the entire block. For each coordinate record the first time its counter reaches or exceeds each positive integer multiple of $M\Delta$. Use the first crossing only, including all crossed levels in a single jump. Consult the retained crossing records before emitting another level, even when a name has disappeared from the live counters and later reappears. This prevents duplicate records without maintaining a table for all previously seen names. The total number of records is at most $1/\Delta$ because the sum of the true terminal counts is at most $M$.

Round a recorded time upward to a multiple of $M\Delta$. A prefix reads the highest level recorded by that time, or zero. At the last grid time before or at the query, the true count exceeds the running maximum by at most $2M\Delta$ by the counter estimate. Rounding the count down costs at most $M\Delta$, and moving from the grid time to the query costs at most $M\Delta$ more. If the time spacing is below one it divides one, so all arrival times are represented exactly. Thus each channel underestimates by at most $4M\Delta$. Subtracting positive and negative channels has error at most this same bound.

Both the time index and the level use $O(\log(2/\Delta))$ bits. To coarsen, keep just the levels on the new grid and round their times upward again. Nested ceiling operations compose exactly. The underlying counter was more accurate than needed and its error is charged only once. No exact timestamps or running counters are needed after closure.
\end{proof}

\smallhead{From vectors to test functionals.}
Let $\delta_x$ denote evaluation at $x$. Within one block use Lemma~\ref{lem:history} on $U_\ell(x)$ at tolerance $\Delta 2^\ell$ if this is less than one. Otherwise use zero. The pairings in Lemma~\ref{lem:feature} produce a finite linear functional $S_b$ for each prefix of $b$ observations in the block, with $S_0=0$ and
\begin{equation}\label{eq:partial}
 \left\| S_b-\sum_{i=1}^b\delta_{x_i}\right\|_{\calA^*}
 \le C M\sum_{\ell\ge0}4^{-\ell}\Delta 2^\ell
 \le C M\Delta .
\end{equation}
The indexing of tokens in this display is local to the block. The omitted levels satisfy the same estimate. Because $\sum_\ell(1+\ell)2^{-q\ell}<\infty$, the sealed block costs
\begin{equation}\label{eq:block}
 O\left(\Delta^{-q}\log(2d/\Delta)\right)
\end{equation}
bits plus $O(\Delta^{-q}\log(2M))$ while open. It can be coarsened by increasing $\Delta$, also dropping spatial degrees. The entire representation and every prefix functional are independent of the network.

\section{Scheduling accuracy and stabilizing differences}\label{sec:schedule}

Let $\delta$ be a sufficiently small dyadic constant times $\eps$, rounded down to a power of two. Use epochs $[N,2N-1]$ for $N=1,2,4,\ldots$. In each epoch form successive blocks of length $M=2^{\lfloor\beta\log_2 N\rfloor}$. Thus $N^\beta/2<M\le N^\beta$ and $M$ divides $N$. The active epoch can be incomplete.

\smallhead{Archive.}
Keep all blocks at $\Delta=\delta$. For $\beta=1$ the number of blocks is $O(\log(2n))$. For $\beta<1$ the sum of $N/M$ over epochs is $O_\beta(n^{1-\beta})$. By \eqref{eq:block} and the single open block, these are the claimed archive costs. Sealed blocks have fixed allocated slots for each level, so no pointer of size $\log n$ per block is necessary. The exact count $n$ determines the geometry. The same archive suffices for terminal access if $\beta<1$.

\smallhead{Terminal, $\beta=1$.}
There is one block per epoch. When the active epoch starts at $N_0$, assign the block starting at $N\le N_0$ the tolerance
\[
 \Delta_N=\delta\,2^{\lfloor\log_2(N_0/N)/2\rfloor}.
\]
Coarsen old blocks at each epoch change. Discard blocks with $\Delta_N>\delta_0$, where $\delta_0$ is a sufficiently small fixed dyadic constant and $\delta\le\delta_0$. Their indices form one initial segment $[1,a]$, possibly empty. Then
\begin{equation}\label{eq:discard}
 a\le 2n(\delta/\delta_0)^2.
\end{equation}
The exponent $1/2$ matches the deletion weight below. More generally $0<\gamma<1$ works if the exponent in the tolerance schedule and the deletion weight $(a/i)^\gamma$ are both changed together. Then $a\le 2n(\delta/\delta_0)^{1/\gamma}$, the slot sum has ratio $2^{-\gamma q}$ up to dyadic rounding and the weighted prefix average costs at most $1/(1-\gamma)$. The sum of the retained $\Delta_N^{-q}$ is $O(\delta^{-q})$. Only the current block needs working counters. To seal that block one may discard all still open dyadic intervals, since every realized prefix decomposes into completed intervals. The event scheme likewise discards its live counters. This proves the claimed sizes, apart from verifying the accuracy.

\smallhead{Binning.}
On reading at cut $k$, restrict the records to that prefix. The properties of the completed intervals and the first crossing times ensure that this needs no observation after $k$. In a retained block of size parameter $M$ set $b=\max(1,\Delta M)$, an integer. Partition its available portion into bins of length $b$ and at most one shorter final bin. To each full bin $(u,u+b]$ assign the signed functional
\[
 Q=(S_{u+b}-S_u)/b .
\]
Assign point evaluation at zero to a short final bin. By \eqref{eq:partial}, every $Q$ has norm at most $1+2C$ on $\calA$, because $b\ge\Delta M$. At each bin endpoint the cumulative discrepancy within the block is at most $C'\Delta M$ in this dual norm. Indeed the full-bin differences telescope, and a short final bin costs at most $2b$ more, with $b=\Delta M$ if it exists. The number of bins in the block is $O(1/\Delta)$.

Treat each appended observation as a singleton bin with its own exact point evaluation. For the discarded initial segment, make one bin of weight $a$ with point evaluation at zero. We compare the terminal scheme first to a modified true stream where these $a$ tokens are all zero and their positional vectors are set to $p_a$, including the corresponding positional perturbations. If $a=0$ no modification is made. Constant tokens and offsets on this initial segment give exactly identical fields there at every layer. The modified positional path still satisfies \eqref{eq:bud}.

\smallhead{The actual decoder.}
Let bins have sizes $m_c$ and endpoints $e_c=\sum_{b\le c}m_b$. Use $Q_c$ for their functionals. Compute one field $\widehat z_{j,c}$ per endpoint, initialized at $Ax+b+p_{e_c}$. In \eqref{eq:head} at endpoint $e_c$, replace the uniform prefix average of any source integrand by
\begin{equation}\label{eq:decode}
 \frac{1}{e_c}\sum_{b\le c}m_b Q_b\left[
  y\mapsto F\big(\widehat z_{j,c}(x),\widehat z_{j,b}(y)\big)\right].
\end{equation}
Here $F$ denotes the appropriate scalar coordinate of the numerator or denominator. Use the resulting ratio in \eqref{eq:step}. At the final mean use the same weighted functionals on the readout. For an appended token evaluate its own field at its actual input. Differentiate these operations with the same parameters and positional directions, holding the statistics fixed. This is an approximation to the original masked network. Within a bin it uses a common endpoint, so it is essential to bound the error introduced by grouping. Positivity of the signed approximation to the denominator also needs proof.

\section{The motion of a hypothetical query}\label{sec:motion}

Write $w=\dot z$ for the tangent with respect to any allowed direction. For clarity, with the arguments of $z_i,z_a$ as in \eqref{eq:head}, differentiate by
\begin{align}
 \dot S_{ia}&=w_i^\T Pz_a+z_i^\T\dot Pz_a+z_i^\T Pw_a,\nonumber\\
 (\dot Z_i,\dot V_i)&=\frac1i\sum_{a=1}^i e^{S_{ia}}
    (\dot S_{ia},\ \dot S_{ia}Dz_a+\dot D z_a+D w_a),\nonumber\\
 \dot H_i&=(\dot V_i-H_i\dot Z_i)/Z_i,\label{eq:tang}\\
 G_i&=Bz_i+CH_i+b_j,\qquad
 \dot G_i=\dot Bz_i+B w_i+\dot C H_i+C\dot H_i+\dot b_j,\nonumber\\
 w_{j+1,i}&=w_{j,i}+h_j(1-\tanh^2 G_i)\odot\dot G_i.\nonumber
\end{align}
The initial tangent is $\dot A x+\dot b+\dot p_i$. Vector norms of fields below take the maximum of the scalar norms over coordinates and over the primal and tangent parts. Use $F_{j,i}=(z_{j,i},w_{j,i})$ for such a pair. Constants denoted $C$ may change between lines and are uniform in the sequence, dimension, width and number of layers.

\subsection{Calculus for two arguments}

For a scalar test $f(x,y)$ define
\[
 \normb f=\sum_{u,v\ge0}
 \frac{\rho^{u+v}}{u!v!}
 \left\|\left(\sup_{x,y\in X}|\partial^x_I\partial^y_J f(x,y)|\right)_{|I|=u,|J|=v}\right\|_s .
\]
Use $N(f)$ for the positive-order part of either the one-variable norm or this norm. Both full norms are submultiplicative. Indeed at order $\ell$ the product rule places $j$ derivative positions on the first factor in $\binom\ell j$ ways. For each choice the majorant array of entrywise suprema factors as a tensor up to permutation, so its $\ell_s$ norm is the product. Dividing by $\ell!$ and adding gives the assertion, separately in each variable. In particular
\[
 N(fg)\le \nm f_\infty N(g)+\nm g_\infty N(f)+N(f)N(g).
\]

If $\phi$ is analytic on a neighborhood of a compact real interval and $f$ takes values there, then for sufficiently small $N(f)$,
\[
 N(\phi(f))\le C N(f).
\]
To verify this, take derivative bounds $\sup|\phi^{(k)}|/k!\le C_0 R^{-k}$ on the interval. At a base point, compose the Taylor jets using the positive-order increment of $f$. The same product estimate on that increment, with all constant terms removed, bounds the positive-order sum by $\sum_{k\ge1} C_0 R^{-k}N(f)^k$. Each entry's supremum can be taken separately because the scalar bounds are uniform in the base point. One may first work at each finite degree and then sum the nonnegative bounds. The same result applies to $\phi'$. Consequently on this range the composition is Lipschitz in the full norm, by the identity
\[
 \phi(f)-\phi(g)=(f-g)\int_0^1\phi'(g+t(f-g))\,\rd t
\]
and the triangle inequality at each derivative order. We use $\exp$, $\tanh$, their derivatives and reciprocal on intervals bounded away from zero in the reciprocal case.

For a finite linear combination $Q$ of point evaluations and derivatives, with bounded norm on $\calA$,
\begin{equation}\label{eq:contract}
 \norma{Q_y f}\le\nm Q_{\calA^*}\normb f .
\end{equation}
Indeed the derivatives in $x$ commute with $Q$. For a fixed word $I$ in $x$, apply the functional bound to $\partial_I^x f(x,\cdot)$, take the supremum in $x$, then use Minkowski to move the sum over $y$ orders outside the $\ell_s$ norm in $I$. This gives \eqref{eq:contract} upon summing the $x$ orders. The same proof bounds the positive $x$ orders by $\nm Q_{\calA^*}N(f)$.

\begin{lemma}[Temporal regularity of the real network]\label{lem:slow}
There is a fixed $\rho>0$ such that for every true stream and allowed query
\[
 \norma{F_{j,i}}\le C,\qquad
 \norma{F_{j,i+1}-F_{j,i}}\le C i^{-\beta}.
\]
At every layer the integrands in \eqref{eq:head} and \eqref{eq:tang}, viewed as functions of two hypothetical arguments, have joint norm at most $C$. They are uniformly Lipschitz in the two field arguments in these norms on a fixed neighborhood of the true fields.
\end{lemma}

\begin{proof}
First obtain uniform real bounds. With $R=3B_*+T$ the primal fields satisfy $\nm{z_{j,i}}_\infty\le R$ because $\nm x_{s'}\le1$ and $\tanh$ is bounded on the real line. Scores have magnitude at most $B_*R^2$. Write $c_0=e^{-B_*R^2}$. Every true denominator is at least $c_0$, and $\nm{H_i}_\infty\le B_*R$ by convex averaging. Equation~\eqref{eq:tang} shows that the maximum tangent size $W_j$ satisfies $1+W_{j+1}\le(1+Ch_j)(1+W_j)$, starting at $W_0\le3$. The entries of $\dot S$ are bounded by $R^2+2B_*RW_j$. All operations thereafter have bounded coefficients and are affine in tangent variables. Thus $W_j\le4 e^{CT}$ uniformly. Fix this bound before choosing the analytic neighborhood. Bound the real tangent averages using it and the compact primal ranges, then allow a fixed margin around all those bounds and retain denominators above $c_0/2$. All subsequent positive-order thresholds and Lipschitz constants are chosen on these enlarged ranges before reducing $\rho$.

Let $E_j$ be the largest $N$ over all fields at layer $j$. All pre-update integrands use a fixed number of products, linear sums and analytic gates along any scalar path. Absolute row sums for linear mixing and the total entrywise bound on $P$ charge the sums independently of width. The product and gate estimates give positive-order norms at most $CE_j$ when $E_j$ is sufficiently small. An average with point evaluations preserves these bounds by \eqref{eq:contract}. For reciprocal use the compact positive range of the true denominator. Each residual increment thus has positive-order norm at most $Ch_j E_j$. Starting with $E_0\le B_*\rho$, take $\rho$ small enough that $B_*\rho e^{CT}$ stays within all the required thresholds. This proves uniform bounds, with positive-order norms as small as any fixed permissible threshold by a further reduction in $\rho$. The Lipschitz estimates above then apply in a fixed full-norm neighborhood. The map from the query field and four head averages $(Z,V,\dot Z,\dot V)$ to the primal and tangent residual increments before multiplying by $h_j$ is Lipschitz there as well, provided the average inputs remain close to their true values.

To compare positions $i$ and $i+1$, first keep the query field fixed. All $i$ old source fields and their evaluations are identical at the two reads by causality. The extra summand and the change in normalization together cost at most $2C/(i+1)$ in the field norm. Then change the query field, at cost $C\norma{F_{j,i+1}-F_{j,i}}$. One can compare directly between the two bounded true calculations using the positive interval for their denominators. With $D_{j,i}=\norma{F_{j,i+1}-F_{j,i}}$ we get
\[
 D_{j+1,i}\le(1+Ch_j)D_{j,i}+Ch_j/i,\qquad D_{0,i}\le B_* i^{-\beta}.
\]
Iteration and $0\le\beta\le1$ give the result. This bound concerns functions of a common hypothetical input. It would be false in general for the evaluated states $z_{j,i}(x_i)$.
\end{proof}

\section{Control of every causal step}\label{sec:error}

Use the modified true stream of Section~\ref{sec:schedule} until stated otherwise. For the archive and for $\beta<1$ define $\sigma(i)=\delta$. For the terminal scheme at $\beta=1$ put
\[
 \sigma(i)=
 \begin{cases}
 \min(\delta_0,\delta\sqrt{n/i}),&i\le n,\\
 \delta,&i>n.
 \end{cases}
\]
At each retained block in the latter scheme $\Delta_N\le C\sigma(i)$ for all its indices. In either case $\sigma$ is nonincreasing, and for $j\le i$, $\sigma(j)\le \sqrt{i/j}\,\sigma(i)$. In particular
\begin{equation}\label{eq:hardy}
 \frac1{e_c}\sum_{b\le c}m_b\sigma(e_b)\le
 \frac1{e_c}\sum_{i\le e_c}\sigma(i)\le 2\sigma(e_c).
\end{equation}

\begin{lemma}[Integrated error on the true fields]\label{lem:integrate}
At any endpoint $e_c$, use the true query field there and the true source fields at each bin endpoint in \eqref{eq:decode}. For the primal and tangent averages the resulting error relative to the actual true average is at most $C\sigma(e_c)$ in the one-variable analytic norm. The corresponding conclusion holds for the final mean and its differential.
\end{lemma}
\begin{proof}
Consider the source integrands $f_i(x,y)$ at fixed query position and layer. By Lemma~\ref{lem:slow}, $\normb{f_i}\le C$ and $\normb{f_{i+1}-f_i}\le C i^{-\beta}$. These inequalities hold also for the readout and its tangent, which need no query argument. In a retained block starting in epoch $N$ the sum of successive differences over that block is $O(M N^{-\beta})=O(1)$.

First replace $f_i$ within each bin by $f_{e_b}$. For a singleton there is no error. Any other bin has length at most $\Delta M$, so the error in each summand is at most $C\Delta M N^{-\beta}\le C\Delta$. Next write $D_b=m_b Q_b-\sum_{i\in b}\delta_{x_i}$, where $i\in b$ means membership in bin $b$. Starting afresh at each block, its cumulative sums $P_l=\sum_{b\le l}D_b$ have dual norm at most $C\Delta M$ by construction. Up to a local endpoint indexed by $u$, summation by parts gives
\[
 \sum_{b\le u} D_b[f_{e_b}]
   =P_u[f_{e_u}]+\sum_{b<u}P_b[f_{e_b}-f_{e_{b+1}}].
\]
By \eqref{eq:contract} and bounded variation within the block this costs at most $C\Delta M$ in analytic norm, including a partial block. In particular there is no factor equal to the number of bins.

For $\beta<1$ all blocks have tolerance $\delta$. Before any endpoint their total nominal length is at most $2e_c$, accounting for one possible incomplete block. For $\beta=1$ an epoch with start $N\le e_c$ charges at most $C N\sigma(N)\le C\sqrt{Ne_c}\,\sigma(e_c)$. Summing over dyadic $N$ costs $C e_c\sigma(e_c)$. The repeated zero segment has constant fields and is represented exactly. The new suffix uses singleton point evaluations. Dividing by $e_c$ proves the lemma.
\end{proof}

\begin{proof}[Completion of the accuracy assertion in Theorem~\ref{th:main}]
Let $\widehat F_{j,c}$ be the decoder's field pair. Put $d_{j,c}=\norma{\widehat F_{j,c}-F_{j,e_c}}$. Whenever the fields remain in the fixed neighborhood of Lemma~\ref{lem:slow}, inserting the true endpoint fields into the signed averages costs at most
\[
 C\left(d_{j,c}+\frac1{e_c}\sum_{b\le c}m_b d_{j,b}\right).
\]
This uses the joint Lipschitz estimate and the bounded norm of \emph{each} signed functional. The remaining error is at most $C\sigma(e_c)$ by Lemma~\ref{lem:integrate}. If the sum of these bounds is sufficiently small, every approximate denominator remains above $c_0/2$, and the gate and product estimates control the residual increments in the full norm.

Write $R_j=\max_c d_{j,c}/\sigma(e_c)$. Initially $R_0=0$. By \eqref{eq:hardy} and the residual identity we obtain
\[
 R_{j+1}\le (1+Ch_j)R_j+Ch_j .
\]
Choose $\delta_0$ only after fixing the constants of the local estimates. Taking it sufficiently small that $C(1+e^{CT})\delta_0$ lies within every field and average tolerance closes this induction and gives $R_j\le e^{CT}-1$. Thus no positivity of the individual signed weights is assumed. At the final mean the same insertion, \eqref{eq:hardy} and Lemma~\ref{lem:integrate} give error $C\delta$ for the value and tangent. At each appended token the field error alone suffices.

It remains to undo the deletion of the first $a$ observations for a terminal read. Compare the two exact, positive networks at $i>a$. Initial fields coincide there. The first $a$ sources together cost at most $Ca/i$ at each head by the uniform real bounds. The other terms are Lipschitz in the field discrepancies. More explicitly, let $d_{j,i}'$ bound the real sup discrepancy over hypothetical inputs in both parts of the field pair. Then
\[
 d_{j+1,i}'\le d_{j,i}'+Ch_j
 \left(d_{j,i}'+\frac1i\sum_{u=a+1}^i d_{j,u}'+\frac ai\right).
\]
For $a>0$, use the weight $\sqrt{a/i}$ in place of $\sigma(i)$ and the same summation as in \eqref{eq:hardy}. This gives $d_{j,i}'\le C\sqrt{a/i}$. At the final mean also charge the first $a$ readouts directly. The additional error is at most $C\sqrt{a/n}\le C\delta/\delta_0$ by \eqref{eq:discard}. When $a=0$ there is no such error. Taking $\delta$ a sufficiently small constant multiple of $\eps$ completes the proof of accuracy. Every estimate was uniform over the analyst's choices.
\end{proof}

\section{Arithmetic model and evaluation cost}\label{sec:cost}

The streaming algorithms have public constants and thresholds, including those depending on $\eps$ and the fixed real exponents. We count exact real additions, multiplications, divisions, comparisons, elementary exponential evaluations and ordinary indexing. We assume random access to the analyst's parameters and input columns. Grid exponents, fixed constants and comparisons determined entirely by the exponents and $\eps$ can be precomputed. The space bound in Theorem~\ref{th:main} concerns retained \emph{bits}, not real registers. For example, during an interval of length at most $M$ a counter in multiples of $h$ needs $O(\log(2M/h))$ bits. After sealing, a mean rounded on the grid needs only $O(\log(2/h))$. In the event method both indices are bounded by $1/\Delta$. The current count uses a self-delimiting integer code. Workspace for exact arithmetic on a currently arriving input is unrestricted. No claim of numerical conditioning follows.

\smallhead{Finding nonzero arrivals.}
The spatial degrees ever used are at most $C+\log_2(1/\delta)$. Exhaustive enumeration of all $d^\ell$ words is unnecessary. To see this, fix a retained degree and an active rounding step $h$. Every nonzero rounded entry has
\[
 m_I^{1/s'}|y_I|\ge H\omega^\ell h/2 .
\]
For a sorted prefix $J$ of $I$ and remaining word $J'$,
\[
 m_I\le 2^\ell m_Jm_{J'},\qquad
 m_{J'}^{1/s'}|y_{J'}|\le1 .
\]
The first bound counts interleavings, the second uses $\sum m_I|y_I|^r\le1$ at the corresponding length. Hence every such prefix satisfies $m_J^{1/s'}|y_J|\ge2^{-\ell-1}H\omega^\ell h$. At each length the sum of the $r$th powers of the left sides over all sorted prefixes is at most one. Extend only candidates passing this test, using a factor-two upper rounding of the multiplicity weight if needed. The number retained at any length is polynomial in $1/\delta$ since $\omega$ is fixed and every active $h$ is at least an inverse polynomial in $1/\delta$. There are at most $d$ extensions per prefix. Subsets of the current anchor add a fixed factor. This gives polynomial arithmetic per arrival in $d,1/\eps,\log(2n)$, including maintaining the currently active intervals. The ceilings of multiplicity powers may be tabulated by integer partitions of each retained degree, of which there are at most $2^\ell$.

\smallhead{Evaluating the signed functionals.}
Each $Q_b$ is a polynomial-size linear combination of partial derivatives at known points. Indeed each prefix estimate reads at most the allocated slots for its block, and Lemma~\ref{lem:feature} gives the derivative formula. A singleton evaluation on an appended token is a zeroth-order request. For a derivative multi-index $\gamma$ store at its point all Taylor coefficients indexed by $0\le\zeta\le\gamma$ coordinatewise. There are $\prod_i(1+\gamma_i)\le2^{|\gamma|}$ of them. Carry these lists for each bin's source requests and any point readouts. For a pair of requests at a query and source bin, compute the bivariate Taylor coefficients in the Cartesian product of the two lists. This set contains every subindex required by multiplication. For a scalar gate, expand about its degree-zero value and terminate after the sum of the two requested orders. All higher terms vanish in the retained coordinates. Reciprocals use positive degree-zero denominators by the preceding proof. Contract source derivatives, including the factorials that convert coefficients back to derivatives, against $Q_b$. This produces the needed query coefficients for each head average. Iterate \eqref{eq:step} and \eqref{eq:tang} in the same manner. Thus one directly computes a differentiable approximate scalar for each measurement. One need not identify an original stream giving the same statistics.

For $\beta=1$ there are $O(\delta^{-1}\log(2n)+v)$ bins and each bin has only polynomially many requests in $1/\delta$. The named anchors use at most $P_0$ input columns each, and $|\gamma|=O(1+\log(1/\delta))$. With random access, processing a fresh dense token may additionally require reading all $d$ entries, which is covered by the input-projection size. This proves the asserted polynomial operation bound, with time to read the chosen model and continuation counted. For $\beta<1$ the same argument has an additional polynomial dependence on $n^{1-\beta}$. The number of stored names, derivative orders and arithmetic operations can be prohibitive even when the asymptotic rate is small.

\smallhead{A positive substitute if computation is free.}
One can alternatively seek a single genuine history to run all later experiments on. Round each input toward zero at an additional fine dyadic step $g$ before encoding. Then each perturbation has $\ell_{s'}$ norm at most $g^{r\alpha}$. Holding positions fixed, the initial real field evaluations and tangents change by at most $C g^{r\alpha}$. The maximum evaluated discrepancy over time indices thereafter grows by at most $1+Ch_j$ each layer, from the real bounded-score estimates. Thus rounding costs $O(g^{r\alpha})$ uniformly. Choose it to cost at most $\eps/3$ and use accuracy $\eps/3$ in the bit theorem. Enumerate all rounded histories of length $n$ until one gives the same retained bits. Such a match exists and is chosen before any query. The common decoder approximates both rounded histories, so their answers agree to $2\eps/3$ and the substitute works for the original stream. This optional argument uses feasibility comparisons on the fixed grid. The direct decoder above avoids this search.

\section{Lower bounds and the role of positions}\label{sec:lower}

\begin{proof}[Proof of Theorem~\ref{th:lower}]
Two inputs whose responses differ by more than $2\eps$ on one common query cannot share a successful message. For randomized simultaneous success, fix a random tape on which at least two thirds of any finite packing succeed on their requisite queries, by averaging. The counting argument then loses at most a constant number of bits.

\smallhead{One block.}
For $\alpha>0$ take $k_0=\lfloor cK\rfloor$ with $c$ sufficiently small. Greedily pack $k_0$-subsets of $[d]$ at symmetric differences greater than $k_0$. Each choice removes at most
\[
 \sum_{j\le k_0/2}\binom{k_0}{j}\binom{d-k_0}{j}
 \le 2^{k_0}(2ed/k_0)^{k_0/2}
\]
sets from at least $(d/k_0)^{k_0}$ possibilities. For $d\ge K^2$ the logarithm of the packing size is $\Omega(K\log d)$ at sufficiently small $\eps$. Give the chosen coordinates amplitude $k_0^{-1/r}$ and zero elsewhere. Distances in $\ell_{s'}$ are at least $k_0^{-\alpha}$, a sufficiently large multiple of $\eps$. For $\alpha\le0$, instead take sign vectors of amplitude $d^{-1/s'}$. These lie in $X$ since $1/r\le1/s'$. Greedy deletion of Hamming balls of radius $\lfloor d/4\rfloor$ gives exponentially many at Hamming separation at least $d/4$ and thus constant $\ell_{s'}$ separation. The usual infinite-norm convention applies.

Repeat a single chosen vector. A width-one linear read in any unit $\ell_s$ direction is allowed. Duality proves the terminal lower bounds. To obtain the archive bounds choose independently one packed vector for each full epoch $[2^j,2^{j+1}-1]$, repeating it throughout that epoch. Fill any trailing partial epoch with zeros. Two histories differ first on a full epoch, where the preceding history agrees and the differing epoch is at least half of the prefix at its end. Select that cut and a witnessing linear read. There are $\lfloor\log_2(n+1)\rfloor$ independent choices. In any fixed dimension, including one, two choices per epoch along a single axis already force $\Omega(\log(2n))$ bits at small fixed accuracy.

These same packings can be distinguished using the output on one appended zero. Take the chosen unit row for $A$, zero biases, $P=B=0$, $C=D=1$, one step of size one and readout one. The new output is the hyperbolic tangent of the projected sum divided by the new token count, with the division inside the hyperbolic tangent. Normalization loses at most a further factor two. For $\alpha>0$ the projections are bounded by one. For $\alpha\le0$ the chosen packing also has $\ell_{s'}$ norms one. Hence the gate's derivative is at least $\sech^2(1)$ throughout. Choose the original separation constant accordingly.

\smallhead{Position channels with slower decay.}
Fix $0\le\beta<1$ and sufficiently large $n$. Partition a portion of the last half of the stream into $m_0=\Theta(n^{1-\beta})$ full blocks of length $b=\lceil8 n^\beta\rceil$. Use zero elsewhere. A block carries either all zeros or all ones. Choose binary words of length $m_0$ with pairwise Hamming distance at least $m_0/4$, giving $\exp(\Omega(m_0))$ choices. In each block use a nonnegative bump $u$ of height at most $1/2$, zero at both endpoints, rising or falling by at most $n^{-\beta}$ per step and equaling $1/2$ on at least half the block. For example take the minimum of $1/2$ and the distance to the nearer endpoint divided by $n^\beta$. Any choice of signs on these bumps has $\beta$-norm at most one.

Use $z_{0,i}=x_i+p_i$, one local update $z\mapsto z+\tanh z$ of step one and mean readout one. For the differential at $p=0$ choose $\dot p_i$ equal to the bump with sign selected separately on each differing block to align the differences in $\sech^2(x_i)$. The differential is
\[
 \frac1n\sum_i (1+\sech^2(x_i))\dot p_i .
\]
The gap is at least $(1-\sech^2(1))m_0 b/(16n)$, a positive constant. No weights or inputs encode an index lookup in this fixed nominal model. The available differential directions alone determine the cost.

For values, consider offsets $p_i$ equal to the positive bump on blocks where the first word has a one and the second a zero, and zero elsewhere. Compare the response difference between the words with its value at the zero position path. On an active block the change has constant sign, since
\[
 D(t)=1+\tanh(1+t)-\tanh t
\]
is strictly decreasing on $[0,1/2]$. If at least half the differing blocks have the reverse orientation, choose these instead, reversing the sign. At least $m_0/8$ blocks then contribute at least $b(D(0)-D(1/2))/2$ each to the absolute change in the unnormalized difference. Consequently at one of the two paths the absolute mean difference is at least $m_0 b(D(0)-D(1/2))/(32n)$. This gives the value lower bound at small fixed accuracy and completes the proof.
\end{proof}

The position obstruction is deliberately local. The upper bound must also handle the full multilayer causal interactions. As in the linear lower bound, an additional uniform attention step can transfer these mean differences to a fresh token: append zero with position zero, then apply $\tanh$ to the average of the preceding states including this zero. Here one may keep the last input block's endpoint at zero position and use no perturbation on the appended token. In the value argument all states lie in a fixed compact interval. For the differential argument one must also control the varying derivative of this final gate. Restrict the packing to words of the same Hamming weight, losing at most a factor $m_0+1$ by pigeonholing. The nominal means then agree and the last gate contributes a common positive factor. This variant spends total time two.

\section{Sharp joint rates in fixed dimension}\label{sec:fixed}

High dimension makes even a single projection expensive. At fixed dimension the time coordinate can instead determine the price, down to a transition at which individual observations must be resolved. We give the joint dependence on length and accuracy. No condition on $\alpha$ is needed in this section.

\begin{theorem}[Time and precision]\label{th:fixed}
Fix $d,r,s,B_*,T>0$ in the preceding ranges and $0\le\beta\le1$. The length $n$ is public and can be given to the encoder in advance. Count the final sealed message. Put
\[
 F_\beta(n,\eps)=n\log\left(1+\frac1{\eps n^\beta}\right).
\]
For every sufficiently small $\eps>0$, with constants independent of $n$, the optimal numbers of bits are
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
&Terminal&Archive\\
\midrule
$0\le\beta<1$ & $\Theta(F_\beta)$ & $\Theta(F_\beta)$\\
$\beta=1$ & $\Theta(F_1)$ & $\Theta(F_1+\eps^{-1}\log(1+\eps n))$\\
\bottomrule
\end{tabular}
\end{center}
A deterministic encoder makes one pass. In addition to the indicated orders it uses at most $O((1+\log(1/\eps))^d\log(2n/\eps))$ temporary bits between arrivals, including the index. The lower bounds hold with simultaneous randomized success and already apply to values alone, or to positional differentials at one fixed nominal scalar model.
\end{theorem}

For example, at $\beta=1$ a public terminal horizon with $n\eps\ge1$ costs order $1/\eps$ bits, whereas every prefix costs order $(1+\log(n\eps))/\eps$. In a much shorter stream the terminal cost is of order $n(1+\log(1/(n\eps)))$. These fixed-dimensional constants can depend very strongly on $d$. For the upper bound replace $x$ by $x/d$ and $A$ by $dA$, scaling its direction the same way, and work in the $\ell_1,\ell_1$ representation with enlarged fixed budgets. The analytic and temporal stability estimates above then apply to all original $r,s$. A fixed enlargement of the direction bound changes the tangent estimates by a constant by linearity. We now replace the storage of the primitive in \eqref{eq:partial}.

\begin{lemma}[A finite-dimensional primitive]\label{lem:fdprim}
For a block of nominal dyadic length $M$ and dyadic tolerance $0<\delta'\le1/2$, put $\Delta=M\delta'$. There is a one-pass representation of all prefix sums of point evaluations, accurate to $C\Delta$ in $\calA^*$, using
\[
                O\big(M\log(1+1/\Delta)\big)
\]
bits. The size refers to the sealed records. Reads at a prefix use no observations beyond it. A block may stop early.
\end{lemma}

\begin{proof}
A fixed dyadic cell width $\eta$ small enough that $d\eta\le\rho/8$ suffices. Round toward zero to a cell anchor $c$, set $v=(x-c)/\eta$ and use features
$\ind_{\{c(x)=c\}}v^\gamma$ for multi-indices $\gamma$ of degree $l=|\gamma|$. The coordinate is in $[-1,1]$. Its test coefficient is $\eta^l\partial^\gamma f(c)/\gamma!$, at most $8^{-l}\norma f$ by the derivative bound and $l!/\gamma!\le d^l$. The Taylor remainder goes to zero by the same estimate on the segment to $x$. There are at most $C_d(l+1)^{d-1}$ features per degree including cells. It suffices to approximate each scalar cumulative sum to $C(l+1)a_l$ at every prefix, where $a_l=\Delta 2^l$. Omit $a_l\ge M$, since the absolute sum is at most $M$.

For active features round \emph{individual} contributions toward zero to the mesh $\Delta/M$ and add these rounded values exactly. Total error is at most $\Delta$. At specified checkpoints round the cumulative value to mesh $a_l$, retaining the difference from the preceding rounded checkpoint in units of $a_l$, starting at zero. With spacing $H$ between checkpoints, one difference takes $O(\log(2+H/a_l))$ bits. This price is for a difference of two rounded cumulative sums. Recursively rounding an already rounded sum could accumulate excessive error.

\smallhead{Coarse tolerance $\Delta\ge1$.}
For each active feature use spacing $H=a_l$, a dyadic integer dividing $M$. Report the most recent checkpoint. The missing contribution has absolute value at most $a_l$. The total number of bits is bounded by
\[
 C\sum_{l\ge0}(l+1)^{d-1}M/(\Delta 2^l)=O(M/\Delta).
\]

\smallhead{Fine tolerance $\Delta<1$.}
Set $u=1+\log_2(1/\Delta)$ and let $L_0$ be the least power of two at least $u^d$. If $M\le L_0$, simply retain the cell name and each coordinate of $v$ rounded toward zero at mesh $\Delta/M$ for every arrival. A degree-$l$ monomial changes by at most $l\Delta/M$ by telescoping the product. The total cost is $O(Mu)$ since $\log M=O(u)$ in this case. No checkpoint table is needed.

Otherwise group arrivals in intervals of length $L_0$. Retain each cell name and $v$ rounded to mesh $\Delta/L_0$, costing $O(Mu)$ in total. For features with $a_l<L_0$ keep checkpoints at spacing $L_0$. Given a prefix, add its last incomplete group's contribution from these rounded rows to the previous checkpoint. This costs at most $l\Delta$ in extra error. The live sums producing checkpoints still use the true features rounded at mesh $\Delta/M$, independently of the stored rows. With $R=\log_2(L_0/\Delta)=O_d(u)$, all such checkpoints cost
\[
 O\left(\frac{M}{L_0}\sum_{0\le l<R}(l+1)^{d-1}(1+R-l)\right)
     =O(Mu).
\]
For $a_l\ge L_0$ again use spacing $a_l$ and report the most recent checkpoint. These records cost
\[
 O\left(\frac{M}{\Delta}\sum_{l\ge R}(l+1)^{d-1}2^{-l}\right)
 =O\left(\frac{M}{L_0}(R+1)^{d-1}\right)=O(M).
\]
All grids and record locations are public. Checkpoints only require completed intervals. The live block needs $O((1+\log(M/\Delta))^d\log(2M^2/\Delta))$ further bits for accumulators and preceding checkpoints, discarded at closure. The prefix error follows by summing $C(l+1)a_l$ against the coefficient bounds. This proves the lemma.
\end{proof}

\begin{proof}[Upper bounds in Theorem~\ref{th:fixed}]
Use the epochs, blocks and tolerances of Section~\ref{sec:schedule}. In the terminal case $\beta=1$, assign the final age-based tolerances from the start using the public horizon. In particular there is no need to coarsen these records. Apply Lemma~\ref{lem:fdprim} to each retained block with $\delta'$ its assigned tolerance. Form the same differences over bins of length $\max(1,\Delta)$ and use the previous short-bin convention. Differencing after every single token when $\Delta>1$ could give unbounded functionals. At the prescribed bin length the norms are bounded and \eqref{eq:partial} holds, precisely the two approximation properties used in Lemma~\ref{lem:integrate} and the subsequent stability proof. All resulting measurements therefore have the desired accuracy for a sufficiently small constant in the schedule. Only one block requires live sums at a time.

For the archive, an epoch beginning at $N$ costs at most
$C N\log(1+1/(\eps N^\beta))$ bits. When $\beta<1$, put $w=1/(\eps n^\beta)$. For $N\asymp n2^{-j}$, the logarithm is at most $C 2^{\beta j}\log(1+w)$ by concavity. Geometric summation gives the claimed order. For $\beta=1$ sum separately below and above $N=1/\eps$. Each larger epoch costs $O(1/\eps)$. Up to $m=\min(n,1/\eps)$ the sum costs $O(m(1+\log(1/(\eps m))))$, by summing $2^{-j}$ and $j2^{-j}$. This gives the archive expression. For the terminal case at $\beta=1$ the cost at $N$ is bounded by
$C N\log(1+1/(\eps\sqrt{nN}))$. Summation by the first concavity argument with geometric factor $2^{j/2}$ gives $O(F_1)$. The live bit bound follows from $\delta'\ge c\eps$ in each retained block.
\end{proof}

\begin{proof}[Lower bounds in Theorem~\ref{th:fixed}]
We first describe a code on any interval of $m$ indices ending at a cut $k$ with $m\le k\le2m$. The earlier indices, if any, are identical for the pair being compared. It will have log cardinality at least
$c m\log(1+1/(\eps m^\beta))$. Use one coordinate, $x_i\in[1/4,3/4]$ on this interval, and the scalar model
\[
 z_{0,i}=x_i+p_i,\qquad z_{1,i}=z_{0,i}+h\tanh(z_{0,i}),\qquad h=\min(1,T).
\]
Let $\phi(x)=x+h\tanh x$. On $[1/8,7/8]$ there is a constant $c_h>0$ with $-\phi''\ge c_h$. For two histories $x,y$, any nonnegative amplitudes $b_i\le1/8$ supported on the interval can be used when the signed path $p_i=b_i\operatorname{sign}(y_i-x_i)$ satisfies the position budget. The tangent at zero in direction $p$ distinguishes the two means by at least
\begin{equation}\label{eq:bump}
                \frac{c_h}{k}\sum_i b_i|x_i-y_i|.
\end{equation}
For values, compare the difference of the two means at path $p$ with their difference at zero. Integrating the same derivative along the path gives at least \eqref{eq:bump} for the absolute change. Thus at least one of the two value gaps is at least half that bound.

Put $a_*=\eps m^\beta$. If $a_*\le a_0$ for a sufficiently small fixed cutoff, take an alphabet in $[1/4,3/4]$ of spacing $D a_*$ for a sufficiently large constant $D$ and set $b_i=(2m)^{-\beta}/8$ throughout the interval. Arbitrary signs obey the norm constraint, including transitions to zero. Choose words with Hamming distance at least $m/4$. For an alphabet of size $q_0$ sufficiently large, greedy removal of balls of size at most $2^m q_0^{m/4}$ gives log cardinality $\Omega(m\log q_0)$, and $q_0\asymp1/a_*$. Equation~\eqref{eq:bump} is greater than $4\eps$ by choosing $D$ first and then $a_0$.

When $a_*>a_0$, use disjoint consecutive blocks of length
\[
 b=4+\lceil 8D'\eps(2m)^\beta\rceil.
\]
Choose $D'$ a large fixed constant. For sufficiently small $\eps$ we have $D'\eps\le1/8$ and $b\le m/2$ in this regime, since $m^\beta>a_0/\eps$ and $\beta\le1$. On each block use a binary choice of constant input $1/4$ or $3/4$. Use a bump zero at endpoints, the minimum of $D'\eps$ and distance to the nearer endpoint times $(2m)^{-\beta}$. Its plateau covers at least half the block. The sign is constant on a differing block and the signed bumps obey the budget. A binary Hamming packing at relative distance $1/4$ gives log cardinality $\Omega(m/b)$. At least a constant fraction of the interval lies on differing plateaus. Taking $D'$ large gives \eqref{eq:bump} greater than $4\eps$. Since $a_*>a_0$, $m/b$ is comparable to $m\log(1+1/a_*)$ with fixed constants. Unused positions can be filled identically.

Use $m=k=n$ for the terminal lower bound. For the archive at $\beta=1$, use independent codes on all full epochs. Query at the end of the first differing one with zero positions outside it. If $n\eps$ is bounded, the terminal lower bound already suffices up to a constant. Otherwise the epochs with $1/\eps\le m\le(n+1)/2$ contribute order $1/\eps$ each, yielding the additional logarithm. Shared successful messages are excluded by the same tape argument as before. The nominal tangent model is fixed for all words and all cuts.
\end{proof}

The scalar coding ingredient is connected to approximate rank and cumulative frequency representations \cite{rankq,ben}. The joint rate also uses time scales that depend on the spatial degree, a separate code for short partial groups, and stability under re-evaluation of a multilayer causal model. The lower bound for the positional channel uses $T>0$. With $T=0$ the positional contribution to a linear read is known without the data.

\subsection{A positive reconstruction at the same message size}\label{sec:positive}

Approximations to individual cumulative sums can take either sign. Enforcing positivity on their differences separately could introduce a fresh error on every bin. We impose the measurements jointly at the times they were taken.

\begin{proposition}[Positive decoding]\label{prop:fd}
In Theorem~\ref{th:fixed}, the same messages, with constants chosen for this decoder, admit the following reconstruction. After choosing the cut, but before selecting a network or continuation, one can compute a probability rule on each retained bin. The number of support points summed over all bins is $O(B_{\rm bins})$, where $B_{\rm bins}$ is the number of retained bins, counting a short last bin if present. The resulting weighted causal computation preserves all the stated measurements. Every attention normalizer is positive. The linear programs have size polynomial in $1/\eps,\log(2n)$ and $B_{\rm bins}$ for fixed dimension. At $\beta=1$ the number of bins is $O(\eps^{-1}\log(2n))$ for archive reads and $O(\eps^{-1})$ for terminal reads.
\end{proposition}

\begin{proof}
Use the scaled unit $\ell_1$ spatial domain from the beginning of this section. Work separately on the available part of each retained block. Write $b=\max(1,\Delta)$ and keep only whole bins of length $b$ in the following program. A short last bin is treated as in Section~\ref{sec:schedule}. In a block with no whole bins there is nothing to solve.

Form a public candidate list of pairs $(c,v)$, where $c$ is a cell anchor and $v$ has coordinates in $[-1,1]$ on the dyadic mesh $\delta'=\Delta/M$. Keep pairs with $c+\eta v$ in the scaled unit ball. Retain the cell tag even at boundaries. A pair represents evaluation at $c+\eta v$, and its tagged monomials use the supplied $c,v$. For $\Delta<1$ restrict candidates for each singleton bin to the recorded tag and to residuals within $\Delta/\min(M,L_0)$ in sup norm of its recorded residual. These are restrictions on columns, requiring no extra rows of a linear program.

Choose nonnegative masses summing to one for each bin. For every checkpoint actually stored up to the cut let $s_{l,h}$ denote its reconstructed cumulative sum for a particular tagged monomial $g_l$ of degree $l$ at local time $h$. The dependence on the monomial is implicit. Impose
\[
 \left|b\sum_{j\le h/b} \lambda_j(g_l)-s_{l,h}\right|
       \le 4(l+1)a_l,
\]
where $\lambda_j$ denotes the probability rule of bin $j$. All checkpoint times are multiples of $b$. Feasibility follows by rounding each true residual toward zero at mesh $\delta'$, preserving its tag, and using the empirical weights within each bin. The rounded point is coordinatewise no larger in magnitude because the anchor was obtained by rounding toward zero. The residual restriction follows by nesting the grids. Rounding changes a cumulative degree-$l$ sum by at most $M l\delta'=l\Delta$, and the two stages of checkpoint rounding cost at most $\Delta+a_l$.

For any feasible solution the cumulative discrepancy from the true data at a checkpoint is at most $6(l+1)a_l$. Between checkpoints with spacing $a_l$, the two sums can each change by at most $a_l$ because the measures are positive. Between group checkpoints at spacing $L_0$ with $a_l<L_0$, the per-row box constraint and the true row's proximity to its recording give an additional discrepancy at most $2l\Delta$ over the incomplete group. The same estimate covers the short-block scheme with $M$ in place of $L_0$. At omitted degrees the discrepancy is at most $2M\le2a_l$. Thus at every whole bin endpoint the cumulative error has dual norm at most $C\Delta$ by the Taylor estimate in Lemma~\ref{lem:fdprim}. A short final bin costs at most $2\Delta$ more if present. Each individual probability rule has norm one. The integration and stability proofs now apply with these rules. The decoder uses actual point evaluations and ordinary derivatives in the model parameters. The grid, constraints and choice of a solution are independent of those parameters.

It remains to count the support. At $\Delta\ge1$, the number of checkpoint inequalities is at most a constant times $\sum_l(l+1)^{d-1}M/a_l=O(M/\Delta)$. For an incomplete block of available length $m'$ use $m'$ in the numerator instead of $M$, since checkpoints count only full intervals. When $\Delta<1$ and $M>L_0$, there are at most $C(m'/L_0)R^d=O(m')$ inequalities below degree $R$ and $O(m'(R+1)^{d-1}/L_0)=O(m')$ above. Here $R$ is the degree cutoff used in the proof of Lemma~\ref{lem:fdprim}. The short-block scheme has none. Including bin normalizations, the number of constraints apart from nonnegativity is therefore $O(B_{\rm bins})$. A vertex of the feasible polytope has at most this many positive entries, since otherwise a linear dependence among their columns gives a feasible perturbation of both signs. The candidate list has $O_d((1/\delta')^d)$ entries per bin with constants depending on the fixed cells. All data are rational of polynomial bit length. A vertex may be selected by linear programming, for example by successive coordinate minimization. The bin counts follow by summing the inverse tolerances as in Section~\ref{sec:schedule}.
\end{proof}

Positive cubature and noisy moment reconstruction are classical \cite{tchak,hay,musco}. The unmasked companion \cite{fixedlaw} treats a single positive distribution. The temporal point here is that the constraints used for feasibility and the support count are cumulative and placed at degree-dependent times. A cut may change the solution even on a previous bin. Every read still uses only information available by its own cut. This is a construction for fixed dimension, and the spatial grid can be too expensive for high-dimensional observations.

\begin{proposition}[Positive support in high dimension]\label{prop:hd}
Under Theorem~\ref{th:main}, the same messages, up to the choice of constants, admit a model-independent positive reconstruction with $O(\Delta^{-\max(2,s)})$ atoms in each whole bin of a retained block of accuracy $\Delta$. The total support is $O(B_{\rm bins}\eps^{-\max(2,s)})$. This is an existence bound. The polynomial decoding guarantee for the signed scheme is separate.
\end{proposition}
\begin{proof}
For every whole-bin endpoint and retained degree $\ell$, require the reconstructed cumulative $U_\ell$ vector to be within $C M\Delta 2^\ell$ in $\ell_{s'}$ of its stored estimate. Count each probability law with the bin multiplicity. These constraints use only the selected cut and the message. We show they are feasible with the stated support.

Take $p=\max(2,r)<\infty$. For independent samples of a random vector $U$ with $\|U\|_r\le1$, its average of $N$ draws differs from its expectation in expected $\ell_{s'}$ norm by at most $C_{r,s} N^{-1/\max(2,s)}$. Indeed when $r\le2$ and $s'\ge2$ use the Euclidean second moment. When $r>2$, use $s'>r$ and symmetrize by independent copies and random signs. The scalar sign moment bound follows by integrating the subgaussian tail from $\prod_i\cosh(tu_i)\le e^{t^2\sum u_i^2/2}$. Summing those $p$th moments over coordinates bounds the expected norm of the signed sum by
\[
 C_p\left\|\sum_{i=1}^N |U_i|^2\right\|_{p/2}^{1/2}\le C_p\sqrt N.
\]
For $r\le s'<2$ instead use the $s'$th sign moment bounded by the second moment to the power $s'/2$. Subadditivity then bounds the expected norm of the sum by $C N^{1/s'}$.

Apply this estimate to $U_\ell$ of an observation drawn uniformly inside a bin. Use the same $N=\lceil C\Delta^{-\max(2,s)}\rceil$ sampled observations at every degree. The expected sum of norm errors weighted by $2^{-\ell}$ is $O(\Delta)$. Thus one simultaneous realization has error $O(\Delta 2^\ell)$ at each degree. Choose one per bin. Weighting by bin sizes and using Lemma~\ref{lem:history} proves feasibility at every full endpoint. Any feasible list differs from the true cumulative vectors by at most the same order by the triangle inequality. Pairing with $V_\ell$ as in \eqref{eq:partial} proves the required dual error. Each individual law has norm one and the same short-bin convention applies. The stability proof now gives the claimed reconstruction.
\end{proof}

A selection can be made from the nonempty feasible sets specified by the message alone. This argument bounds the number of atoms and does not charge arbitrary real atoms as single bits. Carath\'eodory applied to all ambient feature coordinates would give a bound involving their full dimension. A tractable search might use column generation, but optimizing weighted combinations of the tagged monomials over the input ball is itself a nontrivial subproblem. Polynomial-time positive reconstruction in this high-dimensional setting remains open.

\subsection{Factored heads, rotations and local decay}\label{sec:architecture}

\smallhead{Averaged dot products.}
For a head of dimension $d_h$ take
\[
 S_{ia}=\frac1{d_h}(Q z_i)^\top(K z_a).
\]
If $Q,K$ have absolute row sums at most $B_*$, then $\|Q^\top K/d_h\|_{\en}\le B_*^2$, since each of the $d_h$ row outer products has total absolute mass at most $B_*^2$. Its derivative has norm at most $2B_*$ for unit row perturbations. Thus the same scheme applies with fixed enlarged constants and a constant rescaling of accuracy. Parallel heads concatenated and combined by a row-bounded matrix obey the same estimates by taking a maximum over heads in Lemma~\ref{lem:slow} and the stability proof. These constants are independent of both dimensions and head count. A factor $1/\sqrt{d_h}$ alone would leave a possible $\sqrt{d_h}$ loss.

\smallhead{Rotations.}
If the query and key maps depend on position, the same proof works when they and their perturbations have bounded row norms and consecutive differences $O(i^{-\beta})$ in that norm. Every source map remains fixed when advancing the query. Varying the query map costs an additional $O(i^{-\beta})$ in Lemma~\ref{lem:slow}, and using endpoint maps inside bins incurs the same variation cost as for the position path. This covers planar rotations \cite{rope} with bounded phase increments of that order and corresponding control of the directional maps. For example $\theta_i=c\,i/n$ on the historical segment, with bounded $c$ and its perturbation, qualifies at $\beta=1$. Appended maps are applied exactly and must remain bounded with bounded tangents.

A fast \emph{fixed} frequency does not in itself imply linear archive cost. For a fixed finite list of public frequencies, append their sines and cosines to each token before encoding. Scale the enlarged input by a fixed factor into the unit ball. The known rotations are now linear combinations of those coordinates, and scores are bounded-degree polynomials of the augmented query and source arguments and the fields. The norm calculus in Section~\ref{sec:motion} applies with fixed enlarged constants. In detail, each new coordinate has bounded full norm and positive-order norm $O(\rho)$, so the same recursion for positive-order norms has an extra $Ch_j\rho$ forcing term. The temporal proof compares two positions at the same hypothetical phase, while each observed source retains its actual phase. The stability proof is unchanged. For a fixed finite list this preserves the $\beta=1$ upper bound when any remaining position channels satisfy that constraint. Neither a frequency chosen freely after storage nor its unscaled derivative is covered.

\begin{proposition}[Fixed linear distance penalty]\label{prop:decay}
Add $-\gamma(i-a)$ to each causal score with fixed $\gamma>0$, as in a linear attention bias \cite{alibi}. Fix dimension, architecture budgets and $\beta=1$. At any fixed accuracy a sealed terminal message with public $n$ has size bounded independently of $n$. For $T\ge1$ and sufficiently small fixed error depending on $\gamma$, archive access requires $\Theta(n)$ bits even at dimension one with zero positions.
\end{proposition}
\begin{proof}
The current row provides a uniform positive denominator floor in the unnormalized sums. Each attention weight is bounded by $C e^{-\gamma(i-a)}$. The real state and tangent bounds still follow by convex averaging and the centered score derivative. By differentiating normalized sums on a line segment between bounded fields, discrepancies obey
\[
 d_i^+\le (1+Ch)d_i+Ch\sum_{a\le i} e^{-\gamma(i-a)}d_a.
\]
Omitting rows through $u$ contributes at most $Ch e^{-\gamma(i-u)}$ for $i>u$ by the same denominator bound and tail summation. Iterating in the weight $e^{-\gamma(i-u)/2}$ costs at most $e^{C_\gamma T}$ since the residual geometric sum converges. Thus keeping only the last $W=O_{\gamma,B_*,T}(\log(2/\eps))$ historical rows suffices for every appended response. Uniform token, position and direction errors of size $\eta$ add $O_\gamma(\eta)$ by the same recursion in the constant weight.

Historical means also require the earlier windows. Here is a finite sealed encoding for fixed error. Choose $\eta=c\eps$ and the truncation tolerance sufficiently small. For $n<CW/\eta$ store all tokens on a fixed $\eta$-net. Otherwise omit historical endpoints $i\le\eta n+W$, costing $O(\eta)$ in the mean. For each later endpoint store, in aggregate, the quantized length-$W$ window ending there and the bin of $i/n$ at mesh $\eta^2$. The frequency table has bounded size independent of $n$. Round its masses, including omitted mass, to total variation error $O(\eta)$ using a fixed grid fine enough for the table size. For each occupied bin use one public endpoint in its allowed range. At corresponding window positions both paths and directions differ by $O(\eta)$, since all indices exceed $\eta n$ and the endpoint shift is at most $\eta^2n$. The window averages therefore give the historical sum divided by $n$ to $O(\eta)$ plus the truncation error. Combine with the separately evaluated continuation using the true lengths. The table and last window can be accumulated in one pass with public horizon. This construction may be expensive in dimension, precision and temporary counters.

For archive access choose a constant block length $b$ with $e^{-\gamma b}<1/4$ and fill each block with a freely chosen sign. At a block end append one zero and use one uniform-content head with the prescribed decay, unit value map and a unit step through $\tanh$. The last block has signed numerator magnitude $\sum_{j=1}^b e^{-\gamma j}$. Earlier blocks contribute at most $\sum_{j>b}e^{-\gamma j}$, less than one third of that amount. The denominator is at most $(1-e^{-\gamma})^{-1}$. Thus each sign is recoverable at constant accuracy from the appended response. Counting the independent blocks proves the lower bound. Storing every token at a fixed mesh suffices by the constant-weight estimate.
\end{proof}

\section{Finite checks of temporal compression}

The asymptotic construction uses an analytic radius that can be extremely small. To isolate the new temporal steps we ran two tests without this high-order expansion. The first supplies bounded feature vectors directly. The second uses an alphabet where a single histogram already represents every scalar test exactly.

\smallhead{Vector histories.}
On blocks of length 1,024 with 1,152 coordinates we used $(r,s)=(1,1)$ and $(2,1)$. The input families were signed Gaussian entries with independent mask probability $1/16$, alternating signed basis vectors changing index every three arrivals, a constant vector on 33 coordinates and a cycle of 35 basis vectors. Divide each input by the maximum of one and its $\ell_r$ norm. Use $\Delta=1/32$ and coarsen by factors $1,2,4,8$. At $r=1$ use event thresholds and at $r=2$ use $\theta=3/4$ in the interval hierarchy. We compared every recovered prefix with direct summation. The largest $\ell_\infty$ errors divided by block length times the coarsened tolerance were $0.970$ and $1.566$ or less, respectively. This covers $32{,}768$ prefix comparisons and includes a stream with more equal coordinates than the initial event capacity. The tests used dense arrays to audit the sparse algorithm.

\smallhead{An ordered binary example.}
Use 256 negative and 255 positive tokens in sorted, reversed and randomly permuted order. The model sees the scalar values $x_i\in\{-1,1\}$. Start at $z_{0,i}(x)=x+1/8+p_i$, with $p_i=0$ or $.35\sin(\ln i)$. Use four equal steps of total time one and scalar parameters
\[
 B=1/2,\qquad C=3/4,\qquad D=1,\qquad P=1/2,\qquad b_j=-1/8,\qquad a=1 .
\]
With no position input the exact mean outputs on these three orders were $-.03372$, $.34849$ and $.15150$. Every unordered statistic, including the full empirical distribution, is identical on these sequences.

For storage use two nonnegative indicator coordinates, one per symbol. Keep events independently within each doubling epoch with $\Delta=1/R$. Compute bin functionals from the differences of the two estimated count trajectories. Their masses need not sum to one in a bin. Apply the weighted averages and the same mask on the bin endpoints, using the positional value there. For comparison give the decoder the true histogram within each bin, retaining the same grouping in time. A final comparison uses the ungrouped exact causal calculation. In all cases the initial-bias derivative is computed by the explicit tangent recursion.

\begin{center}
\small
\begin{tabular}{@{}rrrr@{\hspace{1.8em}}rr@{}}
\toprule
& & \multicolumn{2}{c}{Event estimates} & \multicolumn{2}{c}{Exact bin histograms}\\
\cmidrule(lr){3-4}\cmidrule(l){5-6}
$R$ & Bins & Value & Differential & Value & Differential\\
\midrule
4 & 31  & .16161 & .45283 & .12646 & .16533\\
8 & 55  & .07067 & .22617 & .06368 & .05801\\
16 & 95 & .04025 & .11245 & .03150 & .02101\\
32 & 159 & .01553 & .03770 & .01492 & .00906\\
64 & 255 & .00841 & .01749 & .00641 & .00377\\
128 & 383 & .00416 & .00812 & .00209 & .00124\\
256 & 511 & 0 & 0 & 0 & 0\\
\bottomrule
\end{tabular}
\end{center}
{\small\color{graytext}Table 1. Largest absolute errors over six combinations of ordering and positional offset, rounded to five decimals. Differential refers only to the initial bias. No calculation encountered a nonpositive denominator. The final setting retains singleton resolution and is exact on this alphabet.\par}

The two errors can differ substantially. At $R=16$ the worst bias-derivative error with events exceeded $.11$, while time grouping alone gave about $.021$. This is a warning against interpreting a short list of bins as a certified finite solution. The theorem requires smaller tolerances depending on the budgets. The tests measure neither compressed bits on a deployed system nor supervised learning. They check the order-sensitive primitives and the difference between temporal grouping and feature error.

\smallhead{Retrospective cuts and new inputs.}
A follow-up used 127 symbols, 64 negative followed by 63 positive, and a permutation with seed 25145. We kept the smooth positional path. From each archive read 14 cuts including partial bins, append $(+1,-1,+1)$ and evaluate both the new mean and the final appended output. Flipping the unused symbols after each cut preserved the decoded bins in all 112 comparisons. At $R=32$ the largest mean error was $.02263$ and its bias-derivative error reached $.06628$. The maximum last-output error was $.04868$ and the corresponding maximum derivative error was $.17122$. At $R=8$ that last derivative error reached $.76891$. Thus even a somewhat accurate mean need not indicate accurate replay.

The same two streams were used for eight terminal tests with coarsening and an illustrative retirement threshold $1/4$. At $R=8$ the seven oldest symbols were replaced by zeros. The largest resulting mean error was $.18833$ or less. At $R=64$ both types of test recovered the exact outputs and tangents to $10^{-12}$. No empirical tolerance here is asserted to meet the smallness conditions of the proof.

\smallhead{Replication.}
The accompanying \emph{test.py} uses Python 3.12.16 and NumPy 2.3.5 on one BLAS thread. The masked inputs use seed 25143 and the permutation uses seed 25144. Each run regenerates \emph{vectors.csv} and \emph{readers.csv}. The follow-up script \emph{replay.py} regenerates \emph{replay.csv}. These calculations use floating point. The theoretical guarantees assume exact computation.

\subsection{An integer check of the fixed-dimensional code}

We tested the primitive in Lemma~\ref{lem:fdprim} for all $M=2^j$, $0\le j\le8$, and $\delta'=2^{-m}$, $1\le m\le12$. Inputs were two signed normalized residual coordinates on a $2^{-16}$ lattice, with two possible cell tags, using seed 70127. For each prefix and each tagged monomial through degree $m$, including the first omitted degree, we compared the decoded sum with its exact value. We used integer arithmetic with common power-of-two denominators. In 463,988 comparisons the largest absolute errors divided by $(l+1)a_l$ were $0.224$ or less for the short-block code, $0.561$ or less for the partial-group code, $1.5625$ for time checkpoints and $0.417$ or less for omitted terms. This tests the primitive separately from the analytic network calculation.

\subsection{Continuous inputs at matched byte counts}

The one-dimensional experiments below stress the stability of decoding at coarse resolutions. At $n=1023$, a simple code already puts several bits on every row at the largest budget. The asymptotic rate has unspecified constants and does not predict which finite byte budget gives a crossover.

The preceding results concern sufficient accuracies with possibly large constants. As a practical diagnostic we also tested low-order implementations on four streams of 1,023 binary32 scalars. Three streams are the same mixture in increasing, decreasing and shuffled order. The mixture contains 999 scaled beta draws with parameters $(2,5)$ and 24 uniform draws in $[.95,1]$. The fourth stream combines drift, alternating signs and noise passed through $\tanh$. At cuts 63, 255, 767 and 1,023 we appended $(.72,-.83,.11)$. The cuts are aligned with bin boundaries. No reconstruction of arbitrary cuts is claimed for these experiments.

In epoch $N$ use bins of length $\max(1,N/R)$, $R\in\{4,16,32\}$. With a cap $Q\in\{4,8\}$, a bin of length $b$ costs $2\min(b,Q)$ bytes, using signed 16-bit scalars on the grid $1/32767$. Layout and length are public. For $b\le Q$ keep the quantized inputs, still using a common endpoint for the bin. Otherwise compare four summaries.
\begin{enumerate}
\item Moments of Chebyshev polynomials $T_1,\ldots,T_Q$ with public mass. Decode by the interpolatory rule on the $Q+1$ roots of $T_{Q+1}$.
\item Midpoint empirical quantiles of the bin.
\item Centroids of consecutive equal-mass groups after sorting within the bin.
\item A seeded uniform sample without replacement.
\end{enumerate}
The last three rules use positive masses. The moment variant has signed masses. They may produce nonpositive attention denominators, an event we count as a failed read. We also measured a one-scalar mean per bin and a control retaining full-precision rows with common bin endpoints. All measurements use serialized bytes. Sorting, decoder workspace and model descriptions are excluded.

Take $z_{0,i}(x)=Ax+.125+p\sin(\log i)$, $D=a=1$, $b_j=-.125$, and four steps of size $1/4$. For $(A,p,P,B,C)$ we used $(1,.35,.5,.5,.75)$, $(1.25,.8,1.5,3,-2)$ and $(1.5,1,4,4,1)$. Compare to full causal replay for both the mean and the last appended value, and for their derivatives in the initial bias. All 324 prefix checks with changed unused observations passed. In 358 valid short cases the central-difference discrepancy divided by one plus the absolute derivative was below $3.73\cdot10^{-9}$.

\begin{center}
\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
Bytes & $R$ & $Q$ & Invalid signed reads & Full timeline wins\\
\midrule
222&4&4&11&$7/48$\\
382&4&8&9&$37/48$\\
638&16&4&9&$35/48$\\
1,022&16,32&8,4&10&$83/96$\\
1,534&32&8&2&$38/48$\\
\bottomrule
\end{tabular}

\smallskip
{\small\color{graytext}Table 2. Four streams, four cuts and three models per configuration. The 1,022-byte row combines two configurations and 96 comparisons. The final column counts strictly smaller mean-value error for direct time-preserving packing than for the positive centroid rule.}
\end{center}

The signed implementation failed on 41 of 288 reads. All 41 failures persisted with unrounded moments. None of the positive methods had such failures. In a separate follow-up we spent the same bytes on direct scalar quantization at the original times, with the first $i$ observations assigned a total of $\lfloor 8Bi/1023\rfloor$ bits at budget $B$ bytes. This simple baseline frequently won at higher rates. The raw binary32 file has 4,092 bytes. Differences between mean values can obscure much larger derivative errors. At 1,022 bytes, $R=16,Q=8$, for the last parameter setting the largest centroid mean error over the sixteen reads was $0.0349$ or less and the largest error in its bias derivative exceeded $0.674$. These tests offer no universal ranking of summaries.

\subsection{A certified pole with exact moments}

One can isolate the signed failure without floating-point arithmetic or changing tokens. Set $R=Q=4$, let all 1,023 inputs equal $x=1/4$, and append a single 1. Use initial state equal to the input, no positions, scalar score $Pxy$ and value $y$. For this first attention step, 31 initial observations remain uncompressed and 992 use signed interpolation. Write $I_4$ for interpolation at the five roots of $T_5$. The two normalizers at the appended query are
\begin{align*}
 Z(P)&=(1023 e^{P/4}+e^P)/1024,\\
 \widehat Z(P)&=(992(I_4 e^{P\cdot})(1/4)+31 e^{P/4}+e^P)/1024 .
\end{align*}
At $P=6$ we have $4.871< Z(6)<4.872$ and $-8.176<\widehat Z(6)<-8.175$. To check these inequalities, reduce the degree-44 exponential sum modulo $T_5(y)=16y^5-20y^3+5y$ over the rationals before substituting $1/4$ in the interpolant. The uniform tail on $[-1,1]$ is at most $3^6 6^{45}/45!$. For nodes $y_j=\cos((j+1/2)\pi/5)$ the weights at $x$ are
\[
 \frac15\left(1+2\sum_{l=1}^4 T_l(x)T_l(y_j)\right),\qquad 0\le j\le4 ,
\]
by discrete cosine orthogonality. Their absolute sum is at most nine, so the final interpolation error due to truncating the exponential is below $6\cdot10^{-18}$. The accompanying rational calculation evaluates both bounds.

Since $\widehat Z(0)=1$, there is a zero in $(0,6)$. The approximate head output is $\widehat Z'(P)/\widehat Z(P)$ and therefore has a pole even at a multiple zero. This concerns the head before any saturating update. It rules out treating exact low-degree moments as a guarantee of safe normalization for arbitrary bounded scores at that degree. The theorems choose accuracy relative to the model budgets and control every approximate denominator.

\subsection{Two positive decoder tests}

\smallhead{Holding the moment bytes fixed.}
In a follow-up we replaced just the signed Chebyshev interpolation on compressed bins by a probability vector on the 129 nodes $j/64$, $-64\le j\le64$, minimizing the maximum absolute error in the stored Chebyshev moments. This is an independent fit in each bin. We checked all original archive hashes. All 848 linear programs succeeded, with maximum residual below $0.002218$. The 288 reads had no normalization failure. Among the 41 previously invalid reads the new rule beat the equal-byte centroid control on 19 mean errors and 13 mean-derivative errors. The largest mean-derivative errors on these 41 reads were $0.53443$ and $0.32859$ respectively, rounded. Restoring a valid attention ratio can leave large errors.

\smallhead{Cumulative constraints across bins.}
We separately implemented the coarse-tolerance mechanism of Proposition~\ref{prop:fd} with deliberately small grids. In an epoch $[M,2M)$ where $M\ge R$, take $R=8$ or $16$ bins and seven spatial tags $c$ obtained by truncating $4x$ toward zero and clipping to $[-3,3]$. Use residual $v=4x-c$. At each tag record degrees $0\le l<\log_2 R$. Round individual contributions toward zero to multiples of $1/R$. At each multiple of $H=(M/R)2^l$ round the cumulative sum down to mesh $H/F$ with $F=1$ or $8$. The differences in mesh units belong to $[-F,F]$, taking $\lceil\log_2(2F+1)\rceil$ bits. Earlier epochs use singleton bins with inputs rounded to $1/R$ at $\log_2 R+2$ bits per input. Each archive ends with zero padding to a whole byte.

For each needed epoch portion we fit one probability vector per bin on a residual grid of step $1/R$ respecting the tag sign. We minimize the maximum cumulative discrepancy divided by $(l+1)H$, using only checkpoints at or before the cut. The same histories, models and branch queries are used as in the main continuous study. The programs access only decoded statistics. The code verifies prefix invariance under reversal of the signs of later inputs. We compare against direct packing on the full timeline at the same byte count.

\begin{center}
\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
Bytes&$R$&$F$&Joint median&Packed median&Joint wins out of 48\\
\midrule
176&8&1&0.15083&0.25492&28\\
327&16&1&0.07820&0.02446&15\\
434&8&8&0.03437&0.01648&14\\
799&16&8&0.01880&0.00069&1\\
\bottomrule
\end{tabular}

\smallskip
{\small\color{graytext}Table 3. Absolute mean-value error. Each comparison pairs a stream, prefix and model. There are only four streams, so the counts are descriptive.}
\end{center}

The 120 linear programs used at most 2,161 variables each, including the common error variable. The largest measured scaled residual was below $0.858$. At most 105 positive masses were used in one epoch calculation. Assembly and fitting took about seven seconds in total on the reference CPU run. All 192 reads had positive denominators. The largest bias-derivative error of the mean exceeded $1.50$ at 176 bytes and $0.58$ at 799 bytes. The comparison strongly favors the simple time-preserving baseline at the largest tested budget. None of these coarse choices uses the potentially much smaller cell width and tolerance required by the asymptotic proof.

\subsection{A sparse high-dimensional check}

We also tested an event record at $d=1000$, $n=4096$, $r=1$, $s=2$. This exploratory diagnostic uses basis vectors, so exact symbol counts replace the analytic spatial expansion. In four successive quarters, each token is the corresponding basis vector among the first four with probability $.72$ and otherwise a uniformly chosen remaining vector. We used one draw, its reversal and a random permutation. These are three orders of one multiset.

In each dyadic epoch beginning at $N$, record every crossing of a multiple of $h=\max(1,N/R)$ by each symbol count, rounding its time up to a bin of $h$ rows. The final singleton uses $h=1$. Use exact live counts as workspace. With public $n,d,R$, the record contains a count of events in $\log_2 R+1$ bits per epoch and each event uses ten bits for the symbol and $\log_2 R$ bits for the bin. Its rank within the symbol determines the crossed level. Give each event weight $h$ at that bin endpoint and give the zero vector the remaining signed mass to reach the bin length. These are exact-count versions of the first-crossing idea. They do not implement the full $q=2$ dyadic hierarchy. An ordered uniform sample instead uses ten bits per sampled ID, with positions drawn without replacement from a public seed and equal weights summing to $n$. It uses the largest sample fitting the same byte ceiling. Another control uses the exact unordered histogram as one bin.

We evaluated four unit Euclidean projection rows supported on the first four coordinates, with two entries $1/2$ and two $-1/2$, and scores $P=0,.8$. Each scalar model takes one unit step with $B=.25$, $C=.8$, $D=1$, zero biases and unit readout. Append the first basis vector. For each read take the maximum absolute error over the final mean, appended response and their initial-bias derivatives. The derivative of the context is $1+P\operatorname{Var}_{\rm tilt}(z)$ by direct differentiation. All tested denominators were positive.

\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Record & $R$ & Bytes & Median error & Maximum\\\midrule
Events & 16 & 182--203 & .01039 & .03106\\
Uniform & 16 & 182--203 & .04680 & .19102\\
Events & 32 & 368--389 & .00601 & .01051\\
Uniform & 32 & 368--389 & .03419 & .11011\\
Unordered & & 1,876 & .09295 & .19316\\
\bottomrule
\end{tabular}
\end{center}
Each event and histogram row covers 24 reads. Uniform rows include eight sampling seeds, giving 192 reads apiece. A lossless ten-bit stream costs 5,120 bytes, or 2,813--3,578 after zlib compression. Charging a dense floating-point array would greatly overstate the saving. The informative projections favor the frequent coordinates in this synthetic stream. There is no claim of comparable performance for arbitrary readers or trained models. The script \emph{burst.py} records all seeds, controls and individual errors.
\section{Limits of the result}

The model allows decisions about architecture and position after storage, within a known class. The strength of the restrictions matters. The score matrix has a total absolute budget, the parameter directions use a specific block norm, and every layer increment spends residual time. Causal order is available, but arbitrary access to past outputs or arbitrary new positional changes is expensive. A length-independent sealed bound for the terminal cut does not cover reading the final input token itself unless it is provided or separately retained. For $\alpha>0$ one may store the last observed token to error $O(\eps)$ in $\ell_{s'}$ by coordinate rounding at step $c\eps^{1/(r\alpha)}$, for $O(b_\eps)$ bits by sparsity. Then the real spatial and tangent bounds allow a last-token read at that cut. No analogous constant number of stored tokens serves every historical cut.

An additive positional path constrained by (3) is essential to the stated scope. A rotary phase entering the score through $\sin(\omega(i-a))$ has a frequency derivative $(i-a)\cos(\omega(i-a))$. Even at fixed $\omega$ this direction can grow with separation. The differential guarantee gives no control of an unscaled frequency perturbation in such an architecture.

The exact arithmetic operation bound allows very large constants and high powers of $1/\eps$. Sharp precision requirements for signed local expansions remain unresolved. So does the joint dependence on accuracy, dimension and time in the intermediate positional regime. Practical use would require comparisons to storing the stream directly, and measurements of the error introduced when fitting these norm constraints to a real model.

\end{document}